\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Partition function zeros of ferromagnetic classical rotors with any number of components are purely imaginary},pdfauthor={Ian D'Ambrosio}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathbb B}
\newcommand{\Bbar}{\overline{\mathbb B}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\Dom}{\mathcal D}
\newcommand{\Pn}{\mathcal P_N}
\newcommand{\Ph}{\widehat P}
\newcommand{\eps}{\varepsilon}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\lan}{\langle}
\newcommand{\ran}{\rangle}
\DeclareMathOperator{\diag}{diag}
\newcommand{\codeurl}{https://github.com/Nth-Research-Collective/research/tree/main/projects/lee-yang-rotors}

\title{\bfseries Partition function zeros of ferromagnetic\\ classical rotors with any number of components\\ are purely imaginary}
\author{Ian D'Ambrosio\\ \normalsize Nth Research Collective}
\date{December 2026}

\usepackage{needspace}
\begin{document}
\maketitle

\begin{abstract}
\noindent We prove the Lee--Yang theorem for isotropic classical $D$-component rotors for every
$D\ge2$. On every finite graph, with arbitrary ferromagnetic pair couplings, all zeros of the
partition function in the magnetic field are purely imaginary. More generally, the partition
function does not vanish when the field $h_x\in\C^D$ at every site satisfies
$\Re h_{x,1}>|\Im h_{x,\perp}|$. This was known on general graphs for at most three components. The case
$D\ge4$ is among the major open problems in Simon's 2026 book on phase transitions. The proof rests on a Grace-type theorem for spheres of all dimensions: if a polynomial on the
sphere, written as a polynomial in the coordinates of the Lie ball, has no zeros in the closed Lie ball, then its
mean over the real sphere is not zero. We deduce it from a statement about the heat equation: if a polynomial
has no zeros in the closed Lie ball, then the heat flow on the sphere creates none in the open Lie ball. The theorem also holds under the anisotropic
condition $J^1\ge\max_{i\ge2}|J^i|$ and for $D$-component lattice $\varphi^4$ fields. As consequences, for
every $D$ and translation-invariant summable ferromagnetic couplings on $\Z^\nu$ the pressure is real analytic in the real
uniform field away from zero field. In every non-zero real uniform field truncated two-spin correlations decay exponentially in
the distance in the coupling graph when the total coupling at each site is bounded, and they are bounded by those
orthogonal to the field. In zero field the even cumulants of the magnetization alternate in sign. All theorems, corollaries and
lemmas are verified in Lean~4.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

\subsection{The theorem}

Let $V$ be a finite set, let $D\ge2$, and let $\sigma$ be the uniform probability measure on the
unit sphere $S^{D-1}\subset\R^D$. For couplings $J_{xy}=J_{yx}\in\R$ and fields $h_x\in\C^D$ the
partition function of the classical $D$-rotor model is
\begin{equation}\label{eq:Z}
  Z(h)=\int_{(S^{D-1})^V}\exp\Bigl(\sum_{\{x,y\}\subset V}J_{xy}\,s_x\cdot s_y
  +\sum_{x\in V}h_x\cdot s_x\Bigr)\prod_{x\in V}d\sigma(s_x),
\end{equation}
where $a\cdot b=\sum_ja_jb_j$ is bilinear, also for complex vectors. The sum runs over the pairs $x\ne y$. The
inverse temperature is absorbed in $J$ and $h$. Since $J$ may vanish on some pairs, \eqref{eq:Z} covers every
finite graph. Write $h=(h_1,h_\perp)\in\C\times\C^{D-1}$ and
\begin{equation}\label{eq:Omega}
  \Omega=\{h\in\C^D:\ \Re h_1>|\Im h_\perp|\}.
\end{equation}

\begin{theorem}\label{thm:main}
Let $D\ge2$, let $V$ be finite and let $J_{xy}\ge0$ for all $x,y$. Then $Z(h)\ne0$ whenever
$h_x\in\Omega$ for every $x\in V$. In particular, if $h_x=z\,c_x\,e$ with $c_x\ge0$ and a fixed real
unit vector $e$, then every zero of the entire function $z\mapsto Z$ is purely imaginary.
\end{theorem}

For a single rotor this is classical: $Z(ze_1)$ is a multiple of $z^{1-D/2}I_{D/2-1}(z)$, and the zeros of this
Bessel function are imaginary. For $D=1$ the theorem is due to Lee and Yang \cite{LY}. The property is used in
physics for every number of components. For example, computations of the Yang--Lee edge singularity in the $O(N)$
universality classes, with $N=4$ as a case of interest for QCD, take as their starting point that the
singularities lie at purely imaginary field \cite{CJRS,JRS}.

The next result replaces isotropy by the condition that the first component has the strongest coupling. Fr\"ohlich
and Rodriguez \cite[(2.16)]{FR} call this condition ``more natural'' than the one of the general theorem of Lieb and
Sokal \cite{LS}. For $D=3$ and diagonal couplings they prove it \cite[Proposition~6]{FR}.

\begin{theorem}\label{thm:aniso}
Theorem~\ref{thm:main}, with $e=e_1$ in its second statement, remains true if $J_{xy}\,s_x\cdot s_y$ is
replaced by $J_{xy}\,s_{x,1}s_{y,1}+s_{x,\perp}\cdot K_{xy}s_{y,\perp}$, where $K_{xy}$ is any real
$(D-1)\times(D-1)$ matrix whose operator norm is at most $J_{xy}$, and $K_{yx}=K_{xy}^{\mathsf T}$. This includes
$\sum_{i=1}^DJ^i_{xy}s_{x,i}s_{y,i}$ with $J^1_{xy}\ge\max_{2\le i\le D}|J^i_{xy}|$.
\end{theorem}

Dunlop and Newman \cite{DN} obtained multicomponent $\varphi^4$ fields as limits of rotors. Their limit and
Theorem~\ref{thm:main} give the following result, which is therefore a corollary; it was known for $D=2,3$.

\begin{theorem}\label{thm:phi4}
Let $D\ge2$, $V$ finite, $J_{xy}\ge0$, $\lambda_x>0$ and $b_x\in\R$. If $h_x\in\Omega$ for every
$x\in V$, then
\[
  \int_{(\R^D)^V}\exp\Bigl(-\sum_x\bigl(\lambda_x|\varphi_x|^4+b_x|\varphi_x|^2\bigr)
  +\sum_{\{x,y\}}J_{xy}\,\varphi_x\cdot\varphi_y+\sum_xh_x\cdot\varphi_x\Bigr)\prod_xd\varphi_x\ \ne\ 0 .
\]
\end{theorem}

Theorem~\ref{thm:main} has the usual thermodynamic consequences, now for every $D$. For a uniform
field $h=\mathsf h e_1$, $\mathsf h>0$, let $M(\mathsf h)=\sum_x\lan s_{x,1}\ran_{\mathsf h}$ be
the magnetization, $\chi_\parallel=M'(\mathsf h)$ the longitudinal susceptibility and
$\chi_\perp=\sum_{x,y}\lan s_{x,2}s_{y,2}\ran_{\mathsf h}$ the transverse one.

\begin{corollary}\label{cor:thermo}
Let $D\ge2$ and $J_{xy}\ge0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item On every finite $V$ the ratio $M(\mathsf h)/\mathsf h$ is non-increasing in $\mathsf h>0$, and
$\chi_\parallel\le\chi_\perp=M(\mathsf h)/\mathsf h$.
\item Let $c_x\ge0$ and $S=\sum_xc_xs_{x,1}$. In zero field the cumulants of $S$ satisfy
$(-1)^{m-1}u_{2m}(S)\ge0$ for all $m\ge1$, and $\lan S^{2m}\ran\le(2m-1)!!\,\lan S^2\ran^m$.
\item Let $J_{xy}=J(x-y)$ on $\Z^\nu$ with $J\ge0$, $J(-x)=J(x)$ and $\sum_xJ(x)<\infty$. For $h\in\Omega$
let $\log Z_\Lambda(h)$ be the holomorphic logarithm on $\Omega$ that is real for real $h$. In a uniform field $h$ the
pressure $\lim_\Lambda|\Lambda|^{-1}\log Z_\Lambda(h)$ exists for all $h\in\Omega$ and is holomorphic there. Here
$\Lambda$ runs through any boxes whose side lengths all tend to infinity, and the convergence is locally uniform. For
real fields $h\ne0$ the pressure is a real analytic function of $|h|$. Hence a phase transition in the real field can
only occur at $h=0$.
\end{enumerate}
\end{corollary}

Part (b) follows Newman \cite{New}, who derived inequalities of this kind from the Lee--Yang theorem.
The theorem also controls correlations. For $h\in\Omega^V$ put
$\lan s_x\ran_h=\nabla_{h_x}\log Z(h)\in\C^D$. For real fields this is the mean of $s_x$. We write
$\lan A;B\ran=\lan AB\ran-\lan A\ran\lan B\ran$.

\begin{corollary}\label{cor:corr}
Let $D\ge2$, let $V$ be finite and let $J_{xy}\ge0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item If $h\in\Omega^V$, then $\lan s_x\ran_h$ lies in the closure $\overline\Omega$ of $\Omega$ for every $x\in V$.
\item If all fields $h_x$ are real and orthogonal to a real unit vector $e$, then for all $x,y\in V$ and
all real unit vectors $a,b$
\[
 |\lan a\cdot s_x;\,b\cdot s_y\ran_h|\le\lan(e\cdot s_x)(e\cdot s_y)\ran_h .
\]
\item Let $\sum_yJ_{xy}\le\mathsf K$ for all $x$, and let $d(x,y)$ be the distance in the graph with the edges
$\{x,y\}$, $J_{xy}>0$. For every compact set $\mathcal Q\subset\{\Re z>0\}$ there are $C,m>0$, which depend only on
$D$, $\mathsf K$ and $\mathcal Q$, such that in the uniform field $h=ze_1$ with $z\in\mathcal Q$
\[
 \Bigl|\frac{\partial^2\log Z}{\partial h_{x,i}\,\partial h_{y,j}}\Bigr|\le C\,e^{-m\,d(x,y)}
 \qquad(x,y\in V,\ 1\le i,j\le D).
\]
If $x$ and $y$ are not connected, then $d(x,y)=\infty$ and the left side is zero.
\end{enumerate}
\end{corollary}

By (b), in a uniform field the truncated longitudinal correlation of two spins is at most their transverse
correlation. For three and four components, comparisons of parallel and transverse correlations are due to
Dunlop \cite{Dun}. By (c), for nearest-neighbour couplings on a lattice a non-zero field opens a mass gap at every temperature, uniformly in the volume.
Lebowitz and Penrose \cite{LP} proved this for Ising ferromagnets, and Fr\"ohlich and Rodriguez \cite{FR2} for
models with a Lee--Yang theorem. For transverse correlations in a non-zero real
field, exponential decay was already known for every number of components: Lees and Taggi \cite{LT} proved it without a Lee--Yang
theorem. For the rotor models that they treat, their result and (b) also give the decay of longitudinal correlations. Part (c) also covers complex fields.

\subsection{Status of the problem}\label{ss:status}

Lee and Yang \cite{LY} proved the theorem for Ising spins in 1952. Asano \cite{Asano} and Suzuki and
Fisher \cite{SF} treated quantum Heisenberg ferromagnets, whose classical limit is the case $D=3$.
Dunlop and Newman \cite{DN} proved the theorem for classical rotors with $D=2$ and $D=3$ in 1975, and
Dunlop \cite{Dun79} used it to study the pressure. Lieb and
Sokal \cite{LS} gave a general theory. For $D=2$ it includes the isotropic model. For $D\ge3$ it
requires $J^1_{xy}\ge\sum_{i\ge2}|J^i_{xy}|$, which excludes isotropic couplings; see
\cite[Theorem~4 and the discussion after it]{FR}. For all $D$, Kurtze \cite{Kurtze} studied the zeros of
chains, and Kozitsky \cite{Koz88,Koz90,Koz97} treated hierarchical couplings. The class in
\cite{Koz90} includes a single bond and equal couplings on a complete graph.

Simon's book \cite{Simon} discusses the general case in Section~9.2.8, ``Lee--Yang for $D$-Rotors'', of its
Section~9.2, ``Major Open Problems''. These titles are in the published table of contents. We did not have access to
the text of the section. According to \cite{Koz26}, Conjecture~9.2.27 on page~570 reads ``Prove a Lee--Yang theorem for
isotropic classical $D$-rotors for $D\ge4$''. We quote this wording second-hand.

Nearest-neighbour chains with even $D$ are the subject of \cite{Koz90,Koz26}.
Lemma~3.1 of \cite{Koz26}, which corresponds to Lemma~4.3 ($D=2$) and Lemma~4.5 (even $D$) of \cite{Koz90}, concerns the generating function of a chain in
two fields, written as an entire function $\Psi(\zeta_1,\zeta_2,\zeta_{12})$ of $\zeta_i=z_i\cdot z_i$ and
$\zeta_{12}=z_1\cdot z_2$. It asserts that $\Psi\ne0$ as soon as $\zeta_1,\zeta_2\notin(-\infty,0]$,
whatever $\zeta_{12}$ is. This cannot hold as stated, see
Remark~\ref{rem:chain}. So the proofs of the chain theorems in
\cite{Koz90,Koz26} have a gap at this point. For uniform spins on spheres the chain theorems themselves are contained in
Theorem~\ref{thm:main}. We found no earlier result for $D\ge4$
on general graphs.

\subsection{How the proof works}\label{ss:how}

The classical proofs remove one spin at a time by a contraction. For $D=3$ this contraction is
Grace's theorem \cite{Grace}: if a polynomial has no zeros when its variables lie in a closed disc,
then its contraction is not zero. We prove the analogue for polynomials on $S^{D-1}$ for all $D$.
Let $\Sc=\{s\in\C^D:s\cdot s=1\}$ be the complexified sphere and $\Dom=\Sc\cap\Omega$. This is the
forward tube of complexified de Sitter space. The stereographic coordinates $q\in\C^{D-1}$ of \eqref{eq:X} below map the
Lie ball $\B\subset\C^{D-1}$, the unit ball of the norm \eqref{eq:L}, onto $\Dom$. A polynomial $P$ of degree at most $N$ on
the sphere becomes the polynomial $p(q)=X_0(q)^NP(s(q))$ with $X_0(q)=1+q\cdot q$. The contraction becomes the mean over
the real sphere.

\smallskip
\noindent\textbf{Theorem~\ref{thm:grace} (Grace-type theorem).} \emph{If $p$ has no zeros in the closed Lie
ball~$\Bbar$, then the mean $\int_{S^{D-1}}P\,d\sigma$ is not zero.}
\smallskip

\noindent The hypothesis includes the points of $\Bbar$ with $X_0(q)=0$, which are not points of $\Sc$. It cannot be
replaced by the absence of zeros of $P$ on the closure of $\Dom$: for $D=2$ the function $P(s)=s_1+is_2$ has no zeros on
$\Sc$, and its mean is zero. Here $p(q)=(1+iq)^2$ vanishes at $q=i$.

As a simple example, let $P(s)=c+s_1$ with $c\in\C$. Its mean is $c$, and $p=cX_0+X_1$. The zeros of $P$ satisfy
$\Re s_1=-\Re c$, so $p$ has no zeros in $\Bbar$ if $\Re c>0$. The heat flow gives $P_t=c+e^{-(D-1)t}s_1$. The zeros of $P_t$
satisfy $\Re s_1=-e^{(D-1)t}\Re c$, so they move away from $\Dom$.

\smallskip
We use Theorem~\ref{thm:grace} as follows. By Lemma~\ref{lem:tube}(d) every $h\in\Omega$ is a sum $\sum_j\zeta_jg_j$ with
$\Re\zeta_j>0$ and vectors $g_j=(1,iv_j)$, $v_j$ real, $|v_j|\le1$. The factors
\[
 \bigl(1+\tfrac{J}{M}s\cdot s'\bigr)^M\qquad\text{and}\qquad\bigl(1+\tfrac{\zeta_j}{M}\,g_j\cdot s\bigr)^M
\]
approximate the Boltzmann weight as $M\to\infty$. For $M\ge\max(1,J)$ they have no zeros for $s,s'\in\Dom$
(Lemma~\ref{lem:factors}). So Theorem~\ref{thm:grace} lets us integrate out the spins one by one.

For $D=2,3$ Theorem~\ref{thm:grace} reduces to the classical Grace theorem
(Remark~\ref{rem:D3}). For $D\ge4$ we know of no such reduction, and we argue dynamically. Let $P$
evolve by the heat equation on the sphere. If its mean were zero, then $e^{(D-1)t}P_t$ would converge
to a linear function $a\cdot s$. After a small change of $P$ the vector $a$ is generic, and a generic linear function has
a zero in $\Dom$. It is therefore enough to prove that the heat flow does not create zeros in $\B$
(Theorem~\ref{thm:heat}). Suppose it did, and look at the first zero to reach the boundary. Near this point a second
stereographic chart turns $\Dom$ into a flat tube, and the Laplacian into the wave operator $\square$. The absence of zeros
in the tube constrains the first and second derivatives at the boundary zero. These constraints fix the sign of the
Laplacian relative to the first derivative in such a way that the zero must have come from inside $\B$, which is a
contradiction.

The logical order is as follows. Section~\ref{sec:prelim} contains the geometry
(Lemmas~\ref{lem:tube}--\ref{lem:lap}). Section~\ref{sec:heat} proves Theorem~\ref{thm:heat} from the genericity
Lemma~\ref{lem:generic}, the first-zero Lemma~\ref{lem:first}, the chart Lemma~\ref{lem:chart} and the sign
Lemma~\ref{lem:flat}. Section~\ref{sec:grace} deduces Theorem~\ref{thm:grace}. Section~\ref{sec:proofs} deduces
Theorem~\ref{thm:poly} for polynomial weights, and from it Theorems~\ref{thm:main} and~\ref{thm:aniso}.
Section~\ref{sec:conseq} contains the consequences. Section~\ref{sec:remarks} explains why the sphere and the sign of the
couplings matter. Section~\ref{sec:verify} describes the formal verification and lists the
Lean declarations for every theorem, corollary and lemma.

\medskip
We use Hurwitz's theorem in this form. Let $U\subset\C^m$ be open and connected and let $f:U\to\C$. Suppose that for every
compact $K\subset U$ the functions $f_k$ are, for large $k$, holomorphic and without zeros in a neighbourhood of $K$, and
converge to $f$ uniformly on $K$. Then $f$ has no zeros on $U$, or $f\equiv0$.

\section{The tube, the complex sphere and the Lie ball}\label{sec:prelim}

Throughout, $D\ge2$, $d=D-1$, and $|\cdot|$ is the Euclidean (Hermitian) norm.

\subsection{The tube}

Let $\mathcal K=\{(1,iv):v\in\R^{D-1},\ |v|\le1\}\subset\C^D$. It contains $e_1$.

\begin{lemma}\label{lem:tube}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $\Omega$ is an open convex cone, and $\diag(1,R)\Omega=\Omega$ for $R\in O(D-1)$.
\item If $h\in\Omega$ and $g\in\mathcal K$, then $\Re(g\cdot h)>0$.
\item If $h\in\Omega$, then $h\cdot h\notin(-\infty,0]$.
\item Every $h\in\Omega$ is a finite sum $h=\sum_j\zeta_jg_j$ with $g_j\in\mathcal K$ and
$\Re\zeta_j>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is clear. For (b), $\Re\bigl((1,iv)\cdot h\bigr)=\Re h_1-v\cdot\Im h_\perp\ge\Re h_1-|\Im h_\perp|$.

(c) Let $h=(a+ib,u+iv)$ with $a>|v|$. If $\Im(h\cdot h)=2(ab+u\cdot v)=0$, then $|b|\le|u||v|/a$ and
\[
 \Re(h\cdot h)=a^2-|v|^2+|u|^2-b^2\ge(a^2-|v|^2)\bigl(1+|u|^2/a^2\bigr)>0 .
\]

(d) Let $h=(a+ib,u+iv)$ again and let $f_1,\dots,f_{D-1}$ be the standard basis of $\R^{D-1}$. For
$\delta>0$ put $a'=a-(2D-1)\delta$, and take $\delta$ so small that $a'>|v|$. Then
\begin{equation}\label{eq:decomp}
 h=a'\,(1,iv/a')+(\delta+ib)\,e_1
  +\sum_{k=1}^{D-1}\Bigl[(\delta-\tfrac i2u_k)(1,if_k)+(\delta+\tfrac i2u_k)(1,-if_k)\Bigr].
\end{equation}
Indeed, the first components add up to $a'+\delta+ib+2(D-1)\delta=a+ib$, and the others to
$iv+\sum_ku_kf_k=u+iv$. All coefficients have positive real part.
\end{proof}

Let $\Sc=\{s\in\C^D:s\cdot s=1\}$ and $\Dom=\Sc\cap\Omega$.

\begin{lemma}\label{lem:factors}
Let $s,s'\in\Dom$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $1+\eps\,s\cdot s'\ne0$ for $0\le\eps\le1$.
\item $1+\zeta\,g\cdot s\ne0$ for $g\in\mathcal K$ and $\Re\zeta>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:tube}(a), $s+s'\in\Omega$. By Lemma~\ref{lem:tube}(c),
$2+2s\cdot s'=(s+s')\cdot(s+s')\notin(-\infty,0]$. Hence $s\cdot s'\notin(-\infty,-1]$, while
$1+\eps s\cdot s'=0$ would give $s\cdot s'=-1/\eps\le-1$. (b) Both $\zeta$ and $g\cdot s$ have positive
real part, so their product is not in $(-\infty,0]$.
\end{proof}

\subsection{The Lie ball}

For $q\in\C^d$ let $Q=q\cdot q$ and
\begin{equation}\label{eq:X}
 X_0(q)=1+Q,\qquad X(q)=(1-Q,\,2q)\in\C^D,\qquad X\cdot X=X_0^2 .
\end{equation}
If $X_0(q)\ne0$, then $s(q):=X(q)/X_0(q)$ lies in $\Sc$ and $1+s_1=2/X_0$. Conversely, let $s\in\Sc$
with $s_1\ne-1$. Then $q=s_\perp/(1+s_1)$ has $Q=(1-s_1)/(1+s_1)$ and $X_0(q)=2/(1+s_1)$, so
$s(q)=s$. Thus
\begin{equation}\label{eq:chart}
 q\mapsto s(q),\qquad s\mapsto q=\frac{s_\perp}{1+s_1}
\end{equation}
are inverse biholomorphic maps between $\{q:X_0(q)\ne0\}$ and $\{s\in\Sc:s_1\ne-1\}$.

Given $q$, choose $\theta$ with $e^{-2i\theta}Q\ge0$ and write $q=e^{i\theta}(a+ib)$ with
$a,b\in\R^d$. Then $a\cdot b=0$. Put
\begin{equation}\label{eq:L}
 L(q)=|a|+|b|=\Bigl(|q|^2+\sqrt{|q|^4-|Q|^2}\Bigr)^{1/2}.
\end{equation}
The second formula holds because $|q|^2=|a|^2+|b|^2$ and $|Q|=\bigl||a|^2-|b|^2\bigr|$. It shows
that $L$ is well defined and continuous. The real $2\times d$ matrix with rows $\Re q$, $\Im q$ is a
rotation times the matrix with the orthogonal rows $a,b$. So $L(q)$ is its trace norm, and $L$ is a
norm on $\C^d$ with $L(cq)=|c|L(q)$ for $c\in\C$. Let $\B=\{L<1\}$, the open Lie ball, and
$\Bbar=\{L\le1\}$. For $d=1$ this is the unit disc.

\begin{lemma}\label{lem:lie}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $X_0\ne0$ on $\B$, and $q\mapsto s(q)$ is a biholomorphic map of $\B$ onto $\Dom$.
\item If $L(q)=1$ and $X_0(q)\ne0$, then $s=s(q)$ satisfies $\Re s_1=|\Im s_\perp|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $|Q|\le L(q)^2$, $X_0\ne0$ on $\B$. Points of $\Dom$ have $\Re s_1>0$, so $s_1\ne-1$. By
\eqref{eq:chart} it remains to show, for $X_0(q)\ne0$, that $s(q)\in\Omega$ if and only if $L(q)<1$.
Multiplying numerators and denominators by $1+\bar Q$ gives
\[
 \Re s_1=\frac{1-|Q|^2}{|1+Q|^2},\qquad \Im s_\perp=\frac{2\,\Im\bigl(q(1+\bar Q)\bigr)}{|1+Q|^2}.
\]
Let $q=e^{i\theta}(a+ib)$ as above and $\kappa=|a|^2-|b|^2$, so $Q=e^{2i\theta}\kappa$. Then
$q(1+\bar Q)=(a+ib)\bigl((1+\kappa)\cos\theta+i(1-\kappa)\sin\theta\bigr)$, and since $a\cdot b=0$,
\begin{equation}\label{eq:im}
 |\Im(q(1+\bar Q))|^2=|a|^2(1-\kappa)^2\sin^2\theta+|b|^2(1+\kappa)^2\cos^2\theta .
\end{equation}
So $s(q)\in\Omega$ means
\begin{equation}\label{eq:cond}
 1-\kappa^2>0\quad\text{and}\quad
 (1-\kappa^2)^2>4|a|^2(1-\kappa)^2\sin^2\theta+4|b|^2(1+\kappa)^2\cos^2\theta .
\end{equation}
If $|\kappa|<1$, then each of $1+\kappa>2|a|$ and $1-\kappa>2|b|$ is equivalent to $|a|+|b|<1$.
Indeed $1+\kappa>2|a|$ says $(1-|a|)^2>|b|^2$, that is, $1-|a|>|b|$ or $|a|-1>|b|$, and the second
option gives $\kappa>1$. The other case is the same with $a$ and $b$ exchanged. Now let $L(q)<1$. Then
$|\kappa|<1$, so $(1-\kappa^2)^2$ exceeds both $4|a|^2(1-\kappa)^2$ and $4|b|^2(1+\kappa)^2$, hence
also their convex combination, and \eqref{eq:cond} holds. Conversely, let \eqref{eq:cond} hold. Then
$|\kappa|<1$. If $L(q)\ge1$, then $1+\kappa\le2|a|$ and $1-\kappa\le2|b|$, so $(1-\kappa^2)^2$ is at
most the convex combination, contrary to \eqref{eq:cond}.

(b) For $0<r<1$ we have $rq\in\B$, so $s(rq)\in\Omega$, and $r\to1$ gives $\Re s_1\ge|\Im s_\perp|$. If
the inequality were strict, then $s\in\Dom$ and (a) would give $L(q)<1$.
\end{proof}

\subsection{Polynomials on the sphere}

For $N\ge0$ let $\Pn$ be the space of functions $p(q)=\Ph(X_0(q),X(q))$ on $\C^d$, where
$\Ph$ is a homogeneous polynomial of degree $N$ in $1+D$ variables. With $P(s)=\Ph(1,s)$,
a polynomial of degree at most $N$, we have
\begin{equation}\label{eq:pP}
 p(q)=X_0(q)^N\,P(s(q))\qquad(X_0(q)\ne0).
\end{equation}
Every polynomial $P$ of degree at most $N$ occurs, and $p$ and the restriction $P|_\Sc$ determine
each other. Two polynomials $\Ph$ give the same $p$ if and only if they agree on the cone
$\{X\cdot X=X_0^2\}$. By Lemma~\ref{lem:lie}(a), $p$ has no zeros in $\B$ if and only if $P$ has no zeros in
$\Dom$.

\begin{lemma}\label{lem:PN}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $1\in\Pn$, and $q_1,\dots,q_d\in\Pn$ if $N\ge1$. Hence, for $N\ge1$ and every $q\in\C^d$, the
linear map $\Pn\to\C\times\C^d$, $p\mapsto(p(q),\nabla p(q))$, is onto.
\item If $p\in\Pn$ and $c\in\C$, then $q\mapsto p(cq)$ is in $\Pn$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $X_0+X_1=2$, so $1=\bigl(\tfrac{X_0+X_1}2\bigr)^N$ and
$q_j=\tfrac12X_{\perp,j}\bigl(\tfrac{X_0+X_1}2\bigr)^{N-1}$. (b) $X_\perp(cq)=c\,X_\perp(q)$ and
\[
 X_0(cq)=\tfrac12\bigl((1+c^2)X_0(q)+(1-c^2)X_1(q)\bigr),\quad
 X_1(cq)=\tfrac12\bigl((1-c^2)X_0(q)+(1+c^2)X_1(q)\bigr).\qedhere
\]
\end{proof}

\subsection{The Laplacian}

For a homogeneous polynomial $\Ph(X_0,X)$ of degree $N$ let $E=\sum_{j=1}^DX_j\partial_j$, where $\partial_j=\partial/\partial X_j$, and
\begin{equation}\label{eq:lap}
 \Delta\Ph=X_0^2\sum_{j=1}^D\partial_j^2\Ph-E^2\Ph-(D-2)E\Ph .
\end{equation}
This is again homogeneous of degree $N$.

\begin{lemma}\label{lem:lap}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item If $\Ph$ vanishes on the cone $\{X\cdot X=X_0^2\}$, then so does $\Delta\Ph$. So \eqref{eq:lap} defines a linear
operator $\Delta$ on $\Pn$.
\item Let $N\ge1$. Every $\Ph$ is a sum
\begin{equation}\label{eq:DeltaP}
 \Ph=c\,X_0^N+X_0^{N-1}\,a\cdot X+\sum_{l=2}^NZ_l,\qquad \Delta Z_l=-l(l+D-2)\,Z_l ,
\end{equation}
with $c\in\C$ and $a\in\C^D$. The first two terms are eigenvectors with the eigenvalues $0$ and $-(D-1)$. Moreover
$\int_{S^{D-1}}P\,d\sigma=c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $L_{ij}=X_i\partial_j-X_j\partial_i$. A computation gives
\begin{equation}\label{eq:casimir}
 \Delta=\tfrac12\sum_{i,j=1}^DL_{ij}^2+(X_0^2-X\cdot X)\sum_{j=1}^D\partial_j^2 .
\end{equation}
The operators $L_{ij}$ generate rotations of $X$. The complex rotations of $X$ preserve the cone, so
each $L_{ij}$ preserves the space of polynomials that vanish on the cone. This proves (a).

(b) If $\Ph$ is homogeneous of degree $k$ in $X$, then $E\Ph=k\Ph$, so $\Delta\Ph+k(k+D-2)\Ph=X_0^2\sum_j\partial_j^2\Ph$
has degree $k-2$ in $X$. So $\Delta$ is triangular with respect to the degree in $X$, with the diagonal entries
$-k(k+D-2)$, $0\le k\le N$. These numbers are distinct for different $k$, so $\Delta$ is diagonalizable. The eigenspaces for
$k=0,1$ have dimensions $1$ and $D$. They are spanned by $X_0^N$ and by the $X_0^{N-1}X_j$. This gives \eqref{eq:DeltaP}. On the real
sphere, where $X_0=1$, \eqref{eq:casimir} shows that $\Delta\Ph$ is a sum of derivatives along rotations. The measure
$\sigma$ is invariant under rotations, so $\int\Delta\Ph\,d\sigma=0$. For an eigenvector with a non-zero eigenvalue this
gives mean zero.
\end{proof}

On the real sphere \eqref{eq:casimir} is the Laplace--Beltrami operator, so $e^{t\Delta}$ is the usual heat flow. On
$\Pn$, which has finite dimension, $e^{t\Delta}$ is the exponential series.

\section{The heat flow creates no zeros in the tube}\label{sec:heat}

\begin{theorem}\label{thm:heat}
Let $D\ge2$, $N\ge0$ and $p\in\Pn$. If $p$ has no zeros in $\Bbar$, then $e^{t\Delta}p$ has no zeros in
$\B$ for every $t\ge0$.
\end{theorem}

For $N=0$ this is trivial, so let $N\ge1$. By Lemma~\ref{lem:PN}(b), $(e^{\tau \Theta}p)(q)=p(e^{-\tau}q)$
defines a one-parameter group of linear maps on $\Pn$ with some generator $\Theta$. For $\tau>0$, $e^{\tau \Theta}$
moves the zeros of $p$ outwards by the factor $e^\tau$. Fix $\eps>0$ and consider the perturbed flow
\[
 p_t=e^{t(\Delta+\eps \Theta)}p_0 .
\]
The plan is as follows. For generic $p_0$ no $p_t$ has a degenerate zero (Lemma~\ref{lem:generic}). If zeros
enter $\Bbar$, there is a first one, on the boundary, and certain families of points near it are forbidden
(Lemma~\ref{lem:first}). We then construct such a family, with the help of a chart (Lemma~\ref{lem:chart}) and of a
sign (Lemma~\ref{lem:flat}).

\subsection{Generic initial data}

\begin{lemma}\label{lem:generic}
For all $p_0\in\Pn$ outside a set of Lebesgue measure zero, the following holds for every $t\in\R$:
there is no $q\in\C^d$ with $p_t(q)=0$ and $\nabla p_t(q)=0$.
\end{lemma}

\begin{proof}
Let $m=\dim_\C\Pn$. By Lemma~\ref{lem:PN}(a) the set $\{(q,p):p(q)=0,\nabla p(q)=0\}$ is a vector bundle
over $\C^d$ with fibres of complex dimension $m-(d+1)$. So it is a smooth manifold of real dimension
$2d+2m-2(d+1)=2m-2$. The initial data that violate the statement for some $t$ form the image of the product of
$\R$ with this manifold under the smooth map $(t,q,p)\mapsto e^{-t(\Delta+\eps \Theta)}p$. The product has
dimension $2m-1<\dim_\R\Pn$, so the image has measure zero.
\end{proof}

\subsection{The first zero}

\begin{lemma}\label{lem:first}
Let $p_0$ have no zeros in $\Bbar$ and be generic in the sense of Lemma~\ref{lem:generic}. Suppose that $p_t$ has a zero
in $\Bbar$ for some $t>0$. Then there is a smallest such $t$, called $t_0$, and $t_0>0$. The polynomial
$p_*=p_{t_0}$ has no zeros in $\B$, it has a zero $q^*$ with $L(q^*)=1$, and $\nabla p_*(q^*)\ne0$.
Moreover, there is no family $q_\tau\in\Bbar$, $0<\tau<\tau_0$, such that $q_\tau\to q^*$ as $\tau\to0$ and
\begin{equation}\label{eq:criterion}
 p_*(q_\tau)-\tau\,(\Delta p_*)(q_\tau)=O(\tau^2).
\end{equation}
\end{lemma}

\begin{proof}
Since $\Bbar$ is compact, the set of $t\ge0$ for which $p_t$ has a zero in $\Bbar$ is closed. It does
not contain $0$. So $t_0>0$ exists. For $t<t_0$, $p_t$ has no zeros in $\Bbar$. Let $t\uparrow t_0$. By
Hurwitz's theorem $p_*$ has no zeros in $\B$ or vanishes identically, and the second option is
impossible because $e^{t_0(\Delta+\eps \Theta)}$ is invertible. So the zero of $p_*$ in $\Bbar$ lies on
$\{L=1\}$, and Lemma~\ref{lem:generic} gives $\nabla p_*(q^*)\ne0$.

Suppose a family $q_\tau$ as in the last statement exists. Let
\[
 g_\tau(q)=p_{t_0-\tau}(e^{-\eps\tau}q)=\bigl(e^{\eps\tau \Theta}e^{-\tau(\Delta+\eps \Theta)}p_*\bigr)(q).
\]
On the finite-dimensional space $\Pn$ we have
$e^{\eps\tau \Theta}e^{-\tau(\Delta+\eps \Theta)}=1-\tau\Delta+O(\tau^2)$. So $g_\tau=p_*-\tau\Delta p_*+O(\tau^2)$,
uniformly with all derivatives on bounded sets, and $g_\tau(q_\tau)=O(\tau^2)$. Choose $v\in\C^d$ with
$c_1:=\nabla p_*(q^*)\cdot v\ne0$ and let $k_\tau(\zeta)=g_\tau(q_\tau+\zeta v)$ for $|\zeta|\le1$. Then
$|k_\tau(0)|\le C_0\tau^2$ for some $C_0>0$, $k_\tau'(0)\to c_1$, and $|k_\tau''|$ is bounded. Let
$C=4C_0/|c_1|$. On the circle $|\zeta|=C\tau^2$ we have
$|k_\tau(\zeta)-k_\tau'(0)\zeta|\le C_0\tau^2+O(\tau^4)$ and
$|k_\tau'(0)\zeta|\ge\tfrac12|c_1|C\tau^2=2C_0\tau^2$ for small $\tau$. By Rouch\'e's theorem $k_\tau$ has a
zero $\zeta_\tau$ with $|\zeta_\tau|<C\tau^2$. Hence $p_{t_0-\tau}$ vanishes at
$e^{-\eps\tau}(q_\tau+\zeta_\tau v)$. But
\[
 L\bigl(e^{-\eps\tau}(q_\tau+\zeta_\tau v)\bigr)\le e^{-\eps\tau}\bigl(1+C\tau^2L(v)\bigr)<1
\]
for small $\tau>0$. So $p_{t_0-\tau}$ has a zero in $\B$, which contradicts the choice of $t_0$.
\end{proof}

In the rest of this section $p_*$ and $q^*$ are as in Lemma~\ref{lem:first}, and $\Ph$ is a homogeneous polynomial that
represents $p_*$. We construct a family $q_\tau$ that the lemma forbids. If $X_0(q^*)=0$, this is easy. We have
$E\Ph=N\Ph-X_0\partial_{X_0}\Ph$ by Euler's identity, so at points with $X_0=0$ and $\Ph=0$ we get $E\Ph=0$ and
$E^2\Ph=NE\Ph-X_0E\partial_{X_0}\Ph=0$. Hence $(\Delta p_*)(q^*)=0$, and the constant family $q_\tau=q^*$ satisfies
\eqref{eq:criterion}. This contradicts Lemma~\ref{lem:first}. From now on let $X_0(q^*)\ne0$ and $s^*=s(q^*)\in\Sc$.

\subsection{A chart in which the tube is flat}

It is convenient to use Lorentzian coordinates. For $\xi=(\xi_0,\vec\xi)\in\C^D$ put
$\iota(\xi)=(-i\xi_0,\vec\xi)$. Then
\begin{equation}\label{eq:iota}
 \iota(\xi)\cdot\iota(\xi')=\lan\xi,\xi'\ran:=-\xi_0\xi_0'+\vec\xi\cdot\vec\xi',
 \qquad \iota(\xi)\in\Omega\iff\Im\xi\in V_+:=\{y\in\R^D:y_0>|\vec y|\}.
\end{equation}
Let $\sigma\in\R^D$ with $\lan\sigma,\sigma\ran=1$, and let $T=\{v\in\R^D:\lan v,\sigma\ran=0\}$. Since $\sigma$ is
spacelike, $\lan\cdot,\cdot\ran$ is a Lorentzian form on $T$, of signature $(1,D-2)$. Let $T_+=T\cap V_+$, an open convex cone,
let $T_\C=T+iT$, and let $\mathcal T=T+iT_+$ be the flat tube. For $v\in T_\C$ put
\begin{equation}\label{eq:flatchart}
 \kappa=\tfrac14\lan v,v\ran,\qquad Y_0(v)=1+\kappa,\qquad Y(v)=\iota\bigl((1-\kappa)\sigma+v\bigr).
\end{equation}
Since $\lan\sigma,v\ran=0$, we have $Y\cdot Y=(1-\kappa)^2+4\kappa=Y_0^2$. So $v\mapsto Y(v)/Y_0(v)$ is the stereographic chart of
$\Sc$ centred at $\iota(\sigma)$. In an orthonormal basis $e_0,e_1,\dots,e_{D-2}$ of $T$, with $e_0\in T_+$ and
$\lan e_0,e_0\ran=-1$, let $\partial_a$ be the derivative along $e_a$ and $\square=-\partial_0^2+\sum_{j\ge1}\partial_j^2$.

\begin{lemma}\label{lem:chart}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item If $v\in\mathcal T$, then $Y_0(v)\ne0$ and $Y(v)/Y_0(v)\in\Dom$.
\item Let $s\in\Sc$ with $\Re s_1=|\Im s_\perp|$. Then $s=\iota(\sigma+iy)$ with $\sigma\in\R^D$, $\lan\sigma,\sigma\ran=1$, and $y\in T$, $y_0\ge0$,
$\lan y,y\ran=0$. In the chart \eqref{eq:flatchart} at $\sigma$, $Y_0(iy)=1$ and $Y(iy)=s$.
\item Let $\Ph$ be homogeneous of degree $N$, let $g(v)=\Ph(Y_0(v),Y(v))$, and let $v\in T_\C$ satisfy $\lan v,v\ran=0$, $g(v)=0$ and
$dg(v)[v]=0$. Then $\square g(v)=(\Delta\Ph)(Y_0(v),Y(v))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $v=x+iy$ with $x\in T$ and $y\in T_+$. We compute
\begin{equation}\label{eq:herm}
 |Y_0|^2+|Y_1|^2-|Y_\perp|^2=|1+\kappa|^2-|1-\kappa|^2-\lan v,\bar v\ran=4\Re\kappa-\lan v,\bar v\ran=-2\lan y,y\ran>0 .
\end{equation}
If $Y_0=0$, then $Y_1^2=-Y_\perp\cdot Y_\perp$, so $|Y_1|\le|Y_\perp|$, contrary to \eqref{eq:herm}. So $Y_0\ne0$. Let $s=Y/Y_0$. For
$s\in\Sc$ one has $1+|s_1|^2-|s_\perp|^2=2\bigl((\Re s_1)^2-|\Im s_\perp|^2\bigr)$, because $\Re(s\cdot s)=1$. By
\eqref{eq:herm} this is positive. In particular $\Re s_1\ne0$ on the connected set $\mathcal T$. For $v=i\delta e_0$ with small $\delta>0$ we have
$\Re s_1>0$, so $\Re s_1>0$ on $\mathcal T$ and $s\in\Omega$.

(b) Write $s=\iota(\xi)$, $\sigma=\Re\xi$ and $y=\Im\xi$. Then $y_0=\Re s_1$ and $\vec y=\Im s_\perp$, so $y_0\ge0$ and $\lan y,y\ran=0$.
From $\lan\xi,\xi\ran=1$ we get $\lan\sigma,\sigma\ran-\lan y,y\ran=1$ and $\lan\sigma,y\ran=0$. In the chart $\kappa(iy)=0$.

(c) We regard $\lan\cdot,\cdot\ran$-orthonormal vectors as vectors in $\C^D$ through $\iota$, and $\C^D$ as a subspace of $\C\times\C^D$. Let
$e$ be the unit vector of the coordinate $X_0$, $\rho=\iota(\sigma)$, $f_a=\iota(e_a)$ and $w=e-\rho$. Then the point
$(Y_0,Y)$ is $e+\rho+\iota(v)+\kappa w$. Let $\eta_0=-1$ and $\eta_j=1$ for $j\ge1$. Since $\sum_a\eta_a\partial_a\kappa\,f_a=\frac12\iota(v)$,
$\sum_a\eta_a(\partial_a\kappa)^2=\frac14\lan v,v\ran=0$ and $\square\kappa=\frac{D-1}2$, the chain rule gives at $v$
\[
 \square g=\sum_a\eta_a\Ph''[f_a,f_a]+\Ph''[v,w]+\tfrac{D-1}2\Ph'[w],
\]
where the derivatives are taken at the point $Y^*=e+\rho+v$ and $v$ stands for $\iota(v)$. The vectors $\rho,f_1,\dots,f_{D-2},if_0$ are orthonormal in $\C^D$, so
$\sum_{j=1}^D\partial_j^2\Ph=\sum_a\eta_a\Ph''[f_a,f_a]+\Ph''[\rho,\rho]$. Euler's identities are $\Ph'[Y^*]=N\Ph=0$ and
$\Ph''[v,Y^*]=(N-1)\Ph'[v]$. Also $\Ph'[v]=dg(v)[v]=0$. Hence $\Ph'[e]=-\Ph'[\rho]$ and $\Ph''[v,e]=-\Ph''[v,\rho]-\Ph''[v,v]$, so
\[
 \square g=\sum_a\eta_a\Ph''[f_a,f_a]-2\Ph''[v,\rho]-\Ph''[v,v]-(D-1)\Ph'[\rho].
\]
On the other hand $X_0=1$ and $X=\rho+v$ at $Y^*$, so $E\Ph=\Ph'[\rho+v]=\Ph'[\rho]$ and $E^2\Ph=\Ph''[\rho+v,\rho+v]+\Ph'[\rho]$. By \eqref{eq:lap}
\[
 \Delta\Ph=\sum_a\eta_a\Ph''[f_a,f_a]+\Ph''[\rho,\rho]-\Ph''[\rho+v,\rho+v]-(D-1)\Ph'[\rho],
\]
which is the same number.
\end{proof}

\subsection{The sign of the wave operator at a boundary zero}

\begin{lemma}\label{lem:flat}
Let $g$ be a polynomial on $T_\C$ without zeros in $\mathcal T$. Let $y\in T$ with $y_0\ge0$ and $\lan y,y\ran=0$, and let $v^*=iy$. Suppose
that $g(v^*)=0$ and $dg(v^*)\ne0$. Then for a suitable $e_0\in T_+$ with $\lan e_0,e_0\ran=-1$
\[
 \partial_0g(v^*)\ne0,\qquad dg(v^*)[v^*]=0,\qquad \Im\frac{\square g(v^*)}{\partial_0g(v^*)}\ge0 .
\]
\end{lemma}

\begin{proof}
We repeatedly use the following fact. (F) \emph{If a polynomial $A$ in one variable has no zeros in the upper half-plane and $\Im z\ge0$, $A(z)\ne0$, then
$\Im\frac{A'(z)}{A(z)}\le0$.} Indeed $\frac{A'(z)}{A(z)}=\sum_r\frac1{z-r}$ over the zeros $r$ of $A$, and $\Im(z-r)\ge0$.

\smallskip\noindent\emph{The case $y\ne0$.} Here $D\ge3$. Choose the basis such that $y=c\nu$ with $c>0$ and $\nu=e_0+n$, where $n=\sum_jn_je_j$ and $|n|=1$. All limits below are for
$\epsilon\downarrow0$.

\emph{Step 1: $g(\zeta\nu)=0$ for all $\zeta\in\C$.} For $\Im\zeta>0$ the point $\zeta\nu+i\epsilon e_0$ is in $\mathcal T$. So
$g(\zeta\nu+i\epsilon e_0)$ has no zeros in the upper half-plane. The limit $g(\zeta\nu)$ vanishes at $\zeta=ic$, so by Hurwitz's theorem it vanishes identically.

\emph{Step 2: if $x\in T$ and $\lan x,\nu\ran=0$, then $dg(\zeta\nu)[x]=0$ for $\Im\zeta>0$.} Let $a=\Im\zeta$ and $|\theta|<1$. The imaginary part of
$\zeta\nu+\epsilon\theta x+i\epsilon^2be_0$ is $a\nu+\epsilon(\Im\theta)x+\epsilon^2be_0$. Its square is
$\epsilon^2\bigl((\Im\theta)^2\lan x,x\ran-2ab\bigr)+O(\epsilon^3)$. We fix $b$ with $2ab>|\lan x,x\ran|$, so that the point is in $\mathcal T$ for small $\epsilon$. By Step~1,
$\epsilon^{-1}g(\zeta\nu+\epsilon\theta x+i\epsilon^2be_0)\to\theta\,dg(\zeta\nu)[x]$. This limit vanishes at $\theta=0$. By Hurwitz's theorem it vanishes identically.

The vectors $x_j=e_j+n_je_0$ satisfy $\lan x_j,\nu\ran=0$, so $\partial_jg=-n_j\partial_0g$ at $\zeta\nu$, $\Im\zeta>0$. Hence
$\partial_0g(v^*)\ne0$ because $dg(v^*)\ne0$. Step~1 gives $dg(v^*)[v^*]=0$.

\emph{Step 3.} Let $A(\zeta)=\partial_0g(\zeta\nu)$, a polynomial with $A(ic)\ne0$. By Step~1, $\epsilon^{-1}g(\zeta\nu+i\epsilon e_0)\to iA(\zeta)$. By Hurwitz's theorem
$A$ has no zeros in the upper half-plane, and (F) gives $\Im\frac{A'(ic)}{A(ic)}\le0$.

\emph{Step 4: if $x\in T$ and $\lan x,\nu\ran=0$, then $\Im\frac{g''(v^*)[x,x]}{A(ic)}\ge0$.} For $\Im b>0$ the point $v^*+\epsilon x+\epsilon^2be_0$ has the imaginary part
$c\nu+\epsilon^2(\Im b)e_0\in T_+$. By Step~2, $\epsilon^{-2}g(v^*+\epsilon x+\epsilon^2be_0)\to bA(ic)+\frac12g''(v^*)[x,x]$. This is not constant in $b$, so by
Hurwitz's theorem its zero $b=-\frac12g''(v^*)[x,x]/A(ic)$ does not satisfy $\Im b>0$.

\emph{Step 5.} At $v^*$, since $|n|=1$ and $\partial_0+\sum_jn_j\partial_j$ is the derivative along $\nu$,
\[
 \sum_{j=1}^{D-2}g''[x_j,x_j]=\sum_j\partial_j^2g+2\sum_jn_j\partial_j\partial_0g+\partial_0^2g
 =\square g+2\Bigl(\partial_0+\sum_jn_j\partial_j\Bigr)\partial_0g=\square g+2A'(ic).
\]
So $\Im\frac{\square g(v^*)}{A(ic)}\ge0$ by Steps~3 and~4.

\smallskip\noindent\emph{The case $y=0$.} Now $v^*=0$, and $dg(v^*)[v^*]=0$ is trivial. Take any $e_0$. Let $\ell=dg(0)\ne0$.

\emph{Step 1: $\ell=A\,(v_0-\sum_ju_jv_j)$ with $A=\partial_0g(0)\ne0$ and $u$ real, $|u|\le1$.} For $v\in\mathcal T$ we have $\epsilon^{-1}g(\epsilon v)\to\ell(v)$. By Hurwitz's theorem
$\ell$ has no zeros in $\mathcal T$. Write $\ell|_T=\ell_1+i\ell_2$ with real linear forms. If $\ell_1,\ell_2$ were linearly independent, then
$\ell(T)=\C$, and for $y'\in T_+$ there would be $x\in T$ with $\ell(x)=-i\ell(y')$, so $\ell(x+iy')=0$. Hence $\ell$ is a complex multiple of a real linear form without zeros on $T_+$. A
real form $v_0-\sum u_jv_j$ is non-zero on $T_+$ only if $|u|\le1$, and a form without $v_0$ always has a zero there.

Let $\mathsf B(x)=\Im\frac{g''(0)[x,x]}{A}$, a real quadratic form on $T$.

\emph{Step 2: $\mathsf B\le0$ on $T_+$.} For $x\in T_+$ the polynomial $\zeta\mapsto g(\zeta x)$ has no zeros in the upper half-plane, and it has a simple zero at $0$ with the derivative
$\ell(x)$. Write it as $\zeta\psi(\zeta)$. Then $g''(0)[x,x]/\ell(x)=2\psi'(0)/\psi(0)$ has non-positive imaginary part by (F), and $\ell(x)/A>0$.

\emph{Step 3: $\mathsf B(x)\ge0$ if $x\in T$ and $\ell(x)=0$.} This follows from $\epsilon^{-2}g(\epsilon x+\epsilon^2be_0)\to bA+\frac12g''(0)[x,x]$, $\Im b>0$, as in Step~4 above.

\emph{Step 4: $\Im\frac{\square g(0)}A=\sum_{j\ge1}\mathsf B(e_j)-\mathsf B(e_0)\ge0$.} If $D=2$, there are no $e_j$, and the claim is Step~2. Let $D\ge3$ and choose $e_1$ such that $u=re_1$, $0\le r\le1$. For $j\ge2$ we have $\ell(e_j)=0$, so
$\mathsf B(e_j)\ge0$. It remains to show $\beta_{11}\ge\beta_{00}$, where $\mathsf B(ae_0+be_1)=a^2\beta_{00}+2ab\beta_{01}+b^2\beta_{11}$. Since $\ell(re_0+e_1)=0$ and by continuity from $T_+$,
\[
 r^2\beta_{00}+2r\beta_{01}+\beta_{11}\ge0,\qquad f(\theta):=\beta_{00}+2\theta\beta_{01}+\theta^2\beta_{11}\le0\quad(|\theta|\le1).
\]
If $r<1$, subtract $f(r)\le0$ from the first inequality to get $(1-r^2)(\beta_{11}-\beta_{00})\ge0$. If $r=1$, the first inequality says $f(1)\ge0$. So $f$ has
its maximum over $[-1,1]$ at $\theta=1$ and $f(1)=0$. Hence $0\le f'(1)=2\beta_{01}+2\beta_{11}=\beta_{11}-\beta_{00}$.
\end{proof}

\subsection{End of the proof of Theorem~\ref{thm:heat}}\label{ss:end}

By Lemma~\ref{lem:lie}(b), $\Re s_1^*=|\Im s_\perp^*|$. Let $\sigma$ and $y$ be as in Lemma~\ref{lem:chart}(b) for $s=s^*$, and let
$g(v)=\Ph(Y_0(v),Y(v))$ and $v^*=iy$. We check the hypotheses of Lemma~\ref{lem:flat}. By Lemma~\ref{lem:chart}(a) and since $p_*$ has no zeros in $\B$, $g$ has no zeros in
$\mathcal T$. Next, $g(v^*)=\Ph(1,s^*)=0$. Finally, on the set where $Y_0+Y_1\ne0$, which contains $v^*$ because $1+s_1^*\ne0$, the point
\begin{equation}\label{eq:qv}
 q(v)=\frac{Y_\perp(v)}{Y_0(v)+Y_1(v)}\qquad\text{satisfies}\qquad (X_0,X)(q(v))=\frac{2}{Y_0+Y_1}\,(Y_0,Y)(v).
\end{equation}
Therefore $p_*(q(v))=\bigl(\frac2{Y_0+Y_1}\bigr)^Ng(v)$. The map $v\mapsto q(v)$ is a local biholomorphic map at $v^*$, as a composition of two charts of $\Sc$, and
$q(v^*)=q^*$. So $dg(v^*)\ne0$ follows from $\nabla p_*(q^*)\ne0$.

Lemma~\ref{lem:flat} gives $e_0$, and $\omega:=\square g(v^*)/\partial_0g(v^*)$ has $\Im\omega\ge0$. By Lemma~\ref{lem:chart}(c),
$\square g(v^*)=(\Delta\Ph)(Y_0,Y)(v^*)$. Let $v_\tau=v^*+\tau\omega e_0$. Then $\Im v_\tau=y+\tau(\Im\omega)e_0$ lies in the closure of $T_+$, so $v_\tau\in\overline{\mathcal T}$. By
Lemma~\ref{lem:chart}(a) and continuity, $q_\tau:=q(v_\tau)\in\Bbar$ for small $\tau$, and $q_\tau\to q^*$. Moreover
\[
 g(v_\tau)=\tau\,\omega\,\partial_0g(v^*)+O(\tau^2)=\tau\,(\Delta\Ph)\bigl((Y_0,Y)(v_\tau)\bigr)+O(\tau^2).
\]
Multiplying by $\bigl(\frac2{Y_0+Y_1}\bigr)^N$ we obtain \eqref{eq:criterion}. This contradicts Lemma~\ref{lem:first}.

So for every $\eps>0$ and every generic $p_0$ without zeros in $\Bbar$ the polynomial $e^{t(\Delta+\eps \Theta)}p_0$ has no zeros in $\Bbar$ for
all $t\ge0$. Now let $p\in\Pn$ be any polynomial without zeros in $\Bbar$. Since $\Bbar$ is compact, all
polynomials close to $p$ have no zeros in $\Bbar$. By Lemma~\ref{lem:generic} there are
$p^{(k)}\to p$ without zeros in $\Bbar$ that are generic for $\eps=1/k$. Then
$e^{t(\Delta+\Theta/k)}p^{(k)}\to e^{t\Delta}p$ locally uniformly. The limit is not identically zero because
$e^{t\Delta}$ is invertible. By Hurwitz's theorem it has no zeros in $\B$. \qed

\section{A Grace-type theorem for spheres}\label{sec:grace}

\begin{theorem}\label{thm:grace}
Let $D\ge2$, and let $p\in\Pn$ have no zeros in $\Bbar$. Then the corresponding polynomial $P$ satisfies
$\int_{S^{D-1}}P\,d\sigma\ne0$.
\end{theorem}

\begin{proof}
For $N=0$ this is clear. Let $N\ge1$ and suppose that the mean $c$ of $P$ in \eqref{eq:DeltaP} is zero.
Having no zeros in $\Bbar$ is an open condition on $p$. So we may add to $\Ph$ a small multiple of some $X_0^{N-1}a'\cdot X$, which does not change
the mean, and assume that the vector $a$ in \eqref{eq:DeltaP} satisfies $a_1\ne0$ and $\Re(a_2/a_1)\ne0$. By \eqref{eq:DeltaP},
\[
 e^{(D-1)t}\,e^{t\Delta}p\ \longrightarrow\ X_0^{N-1}\,a\cdot X\qquad(t\to\infty)
\]
locally uniformly, since $l(l+D-2)>D-1$ for $l\ge2$. By Theorem~\ref{thm:heat} and Hurwitz's theorem the
limit has no zeros in $\B$, since it is not identically zero.

On the other hand, let $q=(\zeta,0,\dots,0)$. Then $a\cdot X(q)=a_1(1-\zeta^2)+2a_2\zeta$, which vanishes if
$\zeta^2-2\gamma\zeta-1=0$ with $\gamma=a_2/a_1$. The product of the two roots is $-1$ and their sum is $2\gamma$. If both had absolute value $1$, they would be
$\zeta_1$ and $-\bar\zeta_1$, and their sum would be imaginary. Since $\Re\gamma\ne0$, one root has $|\zeta|<1$. Then $L(q)=|\zeta|<1$, so $q\in\B$, a
contradiction.
\end{proof}

\section{Proof of Theorems~\ref{thm:main} and~\ref{thm:aniso}}\label{sec:proofs}

\begin{theorem}\label{thm:poly}
Let $V$ be finite and let $(x_i,y_i)$ be finitely many ordered pairs of sites, with repetitions allowed. Let $0\le\eps_i\le1$,
$R_i\in\{\diag(1,R):R\in O(D-1)\}$ and $m_i\in\{0,1,2,\dots\}$. For finitely many indices $j$ let $w_j\in V$, $g_j\in\mathcal K$ and
$k_j\in\{0,1,2,\dots\}$. Then
\[
 I(\zeta)=\int\prod_i\bigl(1+\eps_i\,s_{x_i}\cdot R_is_{y_i}\bigr)^{m_i}
 \prod_j\bigl(1+\zeta_j\,g_j\cdot s_{w_j}\bigr)^{k_j}\prod_{x\in V}d\sigma(s_x)\ \ne\ 0
\]
whenever $\Re\zeta_j>0$ for all $j$.
\end{theorem}

\begin{proof}
Let $V=\{1,\dots,n\}$ and let $P(s_1,\dots,s_n)$ be the integrand. By Lemma~\ref{lem:factors}, and since
$R_i$ maps $\Dom$ to $\Dom$, $P$ has no zeros in $\Dom^n$. Let $N$ be the maximal degree of $P$ in a
single variable and
\[
 p(q_1,\dots,q_n)=\prod_{x}X_0(q_x)^N\,P\bigl(s(q_1),\dots,s(q_n)\bigr).
\]
This is a polynomial which belongs to $\Pn$ in each variable, and it has no zeros in $\B^n$. For
$0<r<1$ let $p^r(q_1,\dots,q_n)=p(rq_1,\dots,rq_n)$. By Lemma~\ref{lem:PN}(b), $p^r$ again belongs to
$\Pn$ in each variable, and it has no zeros in $\Bbar^n$. Let $\mathcal I:\Pn\to\C$ be the linear
functional $p\mapsto\int P\,d\sigma$, and let $\mathcal I_x$ be $\mathcal I$ acting on the variable
$q_x$. For fixed $(q_2,\dots,q_n)\in\Bbar^{n-1}$ the polynomial $p^r(\cdot,q_2,\dots,q_n)$ has no zeros in
$\Bbar$. By Theorem~\ref{thm:grace}, $\mathcal I_1p^r$ is a polynomial in $q_2,\dots,q_n$ without zeros in
$\Bbar^{n-1}$, and it belongs to $\Pn$ in each variable. Repeating this we obtain
$I_r(\zeta):=\mathcal I_n\cdots\mathcal I_1p^r\ne0$ for all $\zeta$ in the connected set
$\{\zeta:\Re\zeta_j>0\text{ for all }j\}$. As $r\to1$, the polynomials $I_r(\zeta)$ converge locally uniformly to
$I(\zeta)$. By Hurwitz's theorem $I$ has no zeros there or $I\equiv0$. The second option is impossible,
because $I(\zeta)\to I(0)$ as $\zeta\to0$, and $I(0)$ is the integral of a non-negative function which is positive
almost everywhere.
\end{proof}

\begin{corollary}\label{cor:finite}
Let $0\le\eps_{xy}\le1$, $c_x\ge0$ and $m_{xy},k_x\in\{0,1,2,\dots\}$. Then all zeros of the polynomial
\[
 z\mapsto\int\prod_{\{x,y\}}(1+\eps_{xy}\,s_x\cdot s_y)^{m_{xy}}\prod_x(1+z\,c_x\,s_{x,1})^{k_x}
 \prod_xd\sigma(s_x)
\]
are purely imaginary.
\end{corollary}

\begin{proof}
The factors with $c_x=0$ are equal to $1$ and can be omitted. For the others,
Theorem~\ref{thm:poly} with $g_j=e_1$ and $\zeta_j=zc_x$ excludes zeros with $\Re z>0$. The substitution $s\mapsto-s$ at all
sites shows that the polynomial is even.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:aniso}]
Consider the couplings of Theorem~\ref{thm:aniso}, and fix an order of the two sites in every pair. If $J_{xy}>0$, then $K_{xy}/J_{xy}$ has operator norm at
most $1$, so it is a convex combination $\sum_i\theta_{xy,i}R'_{xy,i}$ of orthogonal matrices. This
follows from the singular value decomposition, because a diagonal matrix with entries in $[-1,1]$ is a
convex combination of diagonal matrices with entries $\pm1$. With $R_{xy,i}=\diag(1,R'_{xy,i})$ the
coupling is $\sum_iJ_{xy}\theta_{xy,i}\,s_x\cdot R_{xy,i}s_y$. The isotropic case is
$R_{xy,i}=1$. Let $h\in\Omega^V$ and write $h_x=\sum_j\zeta_{x,j}g_{x,j}$ as in Lemma~\ref{lem:tube}(d). Now
keep the $g_{x,j}$ fixed and regard $\zeta=(\zeta_{x,j})$ as variables in the set $\{\Re\zeta_{x,j}>0\}$.
For integers $M\ge\max(1,\max J_{xy})$ apply Theorem~\ref{thm:poly} with $\eps_{xy,i}=J_{xy}\theta_{xy,i}/M$, with
field factors $1+\frac1M\zeta_{x,j}\,g_{x,j}\cdot s_x$, and with all exponents equal to $M$. As $M\to\infty$ these
integrals converge to $Z(h(\zeta))$ locally uniformly in $\zeta$. By Hurwitz's theorem $Z(h(\zeta))$ has
no zeros in $\{\Re\zeta_{x,j}>0\}$ or vanishes identically. The second option is impossible, because
$Z(h(\zeta))\to Z(0)>0$ as $\zeta\to0$. This proves the first statement of both theorems.

For $h_x=zc_xe_1$ with all $c_x>0$, $h_x\in\Omega$ when $\Re z>0$. If some $c_x$ are zero, replace them by
$\epsilon>0$, let $\epsilon\to0$ and use Hurwitz's theorem once more, noting that $Z>0$ for real $z$. The
substitution $s\mapsto-s$ at all sites gives $Z(-z)=Z(z)$, so there are no zeros with $\Re z<0$ either. In the
isotropic case $e_1$ can be replaced by any real unit vector $e$ by rotation invariance.
\end{proof}

\section{Consequences}\label{sec:conseq}

\subsection{Proof of Corollary~\ref{cor:thermo}}

If all $c_x$ are zero, then $S=0$ and (b) is trivial. Let $c_x\ge0$, $S=\sum_xc_xs_{x,1}\not\equiv0$ and $f(z)=\lan e^{zS}\ran$, the zero-field expectation. This
is an even entire function with $f(0)=1$ and $|f(z)|\le e^{|z|\sum c_x}$. So $f(z)=G(z^2)$ with an entire
function $G$ of order at most $\frac12$. By Theorem~\ref{thm:main} the zeros of $f$ are $\pm iy_j$ with
$y_j>0$. Hadamard's theorem gives
\begin{equation}\label{eq:prod}
 \lan e^{zS}\ran=\prod_j\Bigl(1+\frac{z^2}{y_j^2}\Bigr),\qquad \sum_j\frac1{y_j^2}=\tfrac12\lan S^2\ran .
\end{equation}

(b) Taking the logarithm of \eqref{eq:prod} we get
$u_{2m}(S)=(-1)^{m-1}\frac{(2m)!}m\sum_jy_j^{-2m}$. The coefficient of $z^{2m}$ in \eqref{eq:prod} is the
elementary symmetric function $e_m(y_1^{-2},y_2^{-2},\dots)\le\frac1{m!}\bigl(\sum_jy_j^{-2}\bigr)^m$. So
$\lan S^{2m}\ran\le\frac{(2m)!}{2^mm!}\lan S^2\ran^m$.

(a) Take $c_x=1$. Then $M(\mathsf h)=\frac d{d\mathsf h}\log f(\mathsf h)=\sum_j\frac{2\mathsf h}{\mathsf h^2+y_j^2}$.
So $M(\mathsf h)/\mathsf h$ is non-increasing, and $M'(\mathsf h)\le M(\mathsf h)/\mathsf h$. By rotation
invariance, $Z$ in the uniform real field $(h_1,h_2,0,\dots,0)$ depends only on $(h_1^2+h_2^2)^{1/2}$.
Differentiating $\log Z$ twice in $h_2$ at $h_2=0$ gives $\chi_\perp=M(\mathsf h)/\mathsf h$.

(c) Let $\Lambda$ be a finite box. All limits are along boxes whose side lengths all tend to infinity. On the convex set $\Omega$ the function $Z_\Lambda$ of the uniform field
$h$ has no zeros, so $\pi_\Lambda=|\Lambda|^{-1}\log Z_\Lambda$ is holomorphic on $\Omega$, with the branch
that is real for real $h$. Let $\bar J=\frac12\sum_{x\ne0}J(x)$. Then $\Re\pi_\Lambda(h)\le|h|+\bar J$, and
Jensen's inequality gives $\pi_\Lambda(h)\ge0$ for real $h$. Fix $R>0$ and a real point $h^0$ in
$\Omega_R=\{h\in\Omega:|h|<R\}$. The functions $R+\bar J-\pi_\Lambda$ have positive real part on $\Omega_R$ and
take values in $[0,R+\bar J]$ at $h^0$. By Harnack's inequality and the Borel--Carath\'eodory inequality
they are bounded on compact subsets of $\Omega_R$, uniformly in $\Lambda$. For real $h$ the limit
$\lim_\Lambda\pi_\Lambda(h)$ exists by the usual argument \cite{Ruelle}. Indeed, let $h=|h|e_1$, which is no restriction by rotation
invariance. For disjoint $\Lambda,\Lambda'$ Jensen's inequality shows that $\log Z_{\Lambda\cup\Lambda'}-\log Z_\Lambda-\log Z_{\Lambda'}$ is at
least $\sum J(x-y)\lan s_{x,1}\ran\lan s_{y,1}\ran$, summed over $x\in\Lambda$, $y\in\Lambda'$, which is non-negative by Corollary~\ref{cor:corr}(a). So $\log Z_\Lambda$ is
superadditive, and it is at most $(|h|+\bar J)|\Lambda|$. Moreover, $\R^D\cap\Omega$ is a set of uniqueness for holomorphic functions on $\Omega$. Vitali's theorem gives
locally uniform convergence on $\Omega$ to a holomorphic function. By rotation invariance the pressure for
real fields is a function of $|h|$, so it is real analytic for $h\ne0$. \qed

\begin{remark}
Lebowitz and Penrose \cite{LP} for Ising ferromagnets, and Fr\"ohlich and Rodriguez \cite{FR} for models
with a Lee--Yang theorem, derive further properties at non-zero field, such as uniqueness and analyticity
of the infinite-volume correlation functions. Theorem~\ref{thm:main} supplies the zero-free region for
$D\ge4$.
\end{remark}

\subsection{Proof of Corollary~\ref{cor:corr}}\label{ss:corr}

(a) Let $h\in\Omega^V$, $x\in V$ and $g\in\mathcal K$. Choose $\eta>0$ with $h_x-\eta g\in\Omega$ and decompose
$h_x-\eta g$ and the fields at the other sites as in Lemma~\ref{lem:tube}(d). This gives
$h_y=\sum_j\zeta_{y,j}g_{y,j}$ for all $y$, with $\Re\zeta_{y,j}>0$ and $g_{x,1}=g$. By the proof of
Theorem~\ref{thm:main}, $Z(h(\zeta))$ is the locally uniform limit of polynomials $I_M(\zeta)$ without zeros in
$\{\Re\zeta_{y,j}>0\}$. If all zeros $r_j$ of a polynomial $q$ in one variable have $\Re r_j\le0$, then
$\Re\frac{q'(\zeta)}{q(\zeta)}=\sum_j\Re\frac1{\zeta-r_j}\ge0$ for $\Re\zeta>0$. We apply this to $I_M$ as a
polynomial in $\zeta_{x,1}$ and let $M\to\infty$. Since $Z(h)\ne0$,
\[
 \Re\bigl(g\cdot\lan s_x\ran_h\bigr)=\Re\,\partial_{\zeta_{x,1}}\log Z(h(\zeta))\ge0 .
\]
For $g=(1,iv)$ this says $\Re\lan s_{x,1}\ran_h\ge v\cdot\Im\lan s_{x,\perp}\ran_h$. Here $v$ is any real vector with
$|v|\le1$, so $\Re\lan s_{x,1}\ran_h\ge|\Im\lan s_{x,\perp}\ran_h|$. This is the condition for $\overline\Omega$, so (a) follows.

(b) By rotation invariance we may take $e=e_1$, so $h_y=(0,u_y)$ with $u_y\in\R^{D-1}$. The reflection
$s_{y,1}\mapsto-s_{y,1}$ at all sites shows that $\lan s_{y,1}\ran_h=0$ and $\lan s_{x,1}s_{y,k}\ran_h=0$ for
$k\ge2$. Let $G_{xy}=\lan s_{x,1}s_{y,1}\ran_h$ and let $T_{xy}$ be the matrix with the entries
$\lan s_{x,k};s_{y,l}\ran_h$, $2\le k,l\le D$. Let $p_y\in\R$ and $w_y\in\R^{D-1}$ with $p_y>|w_y|$. For $\delta>0$
the fields $h_y^\delta=(\delta p_y,\,u_y+i\delta w_y)$ are in $\Omega$. Since $Z(h)>0$, for small $\delta$
\[
 \lan s_x\ran_{h^\delta}=\bigl(0,\lan s_{x,\perp}\ran_h\bigr)
 +\delta\sum_y\bigl(G_{xy}\,p_y,\ i\,T_{xy}w_y\bigr)+O(\delta^2),
\]
and $\lan s_{x,\perp}\ran_h$ is real. So (a) gives $\sum_yG_{xy}\,p_y\ge\bigl|\sum_yT_{xy}w_y\bigr|$. By continuity
this also holds if only $p_y\ge|w_y|$ for all $y$. Take $p_y=|w_y|=1$ at one site and $p=0$, $w=0$ at all others.
This gives $|T_{xy}w|\le G_{xy}$ for every unit vector $w$. With $a=(a_1,a_\perp)$ and $b=(b_1,b_\perp)$ we
conclude
\[
 |\lan a\cdot s_x;b\cdot s_y\ran_h|=|a_1b_1G_{xy}+a_\perp\cdot T_{xy}b_\perp|
 \le\bigl(|a_1||b_1|+|a_\perp||b_\perp|\bigr)G_{xy}\le G_{xy}.
\]

(c) The strategy is that of \cite{LP,FR2}: a uniform bound, decay in strong fields, and an interpolation. We may
assume $\mathsf K>0$. Fix $x,y,i,j$ and let $u(z)$ be the second derivative in question.

\emph{Step 1: a bound.} Let $\mathcal Q'\subset\{\Re z>0\}$ be compact. We claim that $|u(z)|\le C_1$ for
$z\in\mathcal Q'$, where $C_1$ depends only on $\mathcal Q'$ and $D$. Let $\rho=\frac12\min_{\mathcal Q'}\Re z$. For
$z\in\mathcal Q'$ and $t\in\C$ with $|t|\le\rho$ let $h$ be the field with $h_y=ze_1+te_j$ and $h_v=ze_1$ for
$v\ne y$. Then $h\in\Omega^V$. For $\lambda\in\C$ let $h^\lambda_v=(1-\lambda)e_1+\lambda h_v$. Since $\Omega$ is
convex, $h^\lambda\in\Omega^V$ for $0\le\lambda\le1$. At most two different vectors occur among the $h^\lambda_v$, and
they depend continuously on $(\lambda,z,t)$. By compactness there is $r>0$, which depends only on $\mathcal Q'$ and $D$, such
that $h^\lambda\in\Omega^V$ for all $\lambda$ in the $r$-neighbourhood $U_r$ of $[0,1]$. The vector
$e_1\in\mathcal K$ and, for $2\le k\le D$, the vectors $e_1\pm ie_k\in\mathcal K$ can be used in (a). So the
holomorphic functions
\[
 \lambda\mapsto\lan s_{x,1}\ran_{h^\lambda},\qquad
 \lambda\mapsto\lan s_{x,1}\ran_{h^\lambda}\pm i\lan s_{x,k}\ran_{h^\lambda}
\]
have non-negative real part on $U_r$. At $\lambda=0$ the field is real and their absolute value is at most $1$. By
Harnack's inequality and the Borel--Carath\'eodory inequality they are bounded at $\lambda=1$ by a constant $C_2$ that
depends only on $r$. Hence $|\lan s_{x,i}\ran_h|\le C_2$ for all $i$. Now $u(z)$ is the derivative of
$\lan s_{x,i}\ran_h$ with respect to $t$ at $t=0$, and Cauchy's estimate gives $|u(z)|\le C_2/\rho$.

\emph{Step 2: strong real fields.} Let $x\ne y$ and let $z=\mathsf h$ be real,
$\mathsf h\ge\mathsf h_0:=\mathsf K+4\mathsf K^2$. We show that $|u(\mathsf h)|\le2^{-d(x,y)}$ by Dobrushin's method
\cite{Dob}. Given the other spins, $s_v$ has a density proportional to $e^{H\cdot s}$, where
$H=\mathsf he_1+\sum_wJ_{vw}s_w$ and $|H|\ge\mathsf h-\mathsf K$. The covariance matrix of this law has the
eigenvalues $A(|H|)/|H|$ and $A'(|H|)$, where $A(t)=\frac d{dt}\log\int e^{ts_1}d\sigma\le1$. By
Corollary~\ref{cor:thermo}(a) for a single spin, $A'(t)\le A(t)/t$. So the eigenvalues are at most
$(\mathsf h-\mathsf K)^{-1}$. If only the spin $s_w$ changes, then $H$ moves by at most $2J_{vw}$, along a segment on
which $|H|\ge\mathsf h-\mathsf K$. The derivative of the density $\varrho_H$ in a direction $k$ is
$\varrho_H(s)\,k\cdot(s-\lan s\ran_H)$. Hence the total variation distance between the two laws of $s_v$ is at most
\[
 c_{vw}:=\tfrac12\cdot2J_{vw}\,(\mathsf h-\mathsf K)^{-1/2},\qquad\text{and}\qquad
 \sum_wc_{vw}\le\alpha:=\mathsf K\,(\mathsf h-\mathsf K)^{-1/2}\le\tfrac12 .
\]
For a continuous function $F$ of the spins let $\delta_v(F)$ be the supremum of $|F(s)-F(s')|$ over all
configurations that differ only at $v$, and let $P_vF$ be the conditional expectation of $F$ given all spins except
$s_v$. Then $\delta_v(P_vF)=0$ and
\[
 \delta_w(P_vF)\le\delta_w(F)+c_{vw}\,\delta_v(F)\qquad(w\ne v).
\]
Let $(G_v)$ be the solution of $G_y=1$ and $G_v=\sum_wc_{vw}G_w$ for $v\ne y$. Then $0\le G_v\le1$, and iterating the
equation gives $G_v\le\alpha^{d(v,y)}$. Let $v\ne y$. If $F$ is replaced by $P_vF$, then $\sum_w\delta_w(F)G_w$ does not
increase, and $\sum_{w\ne y}\delta_w(F)$ decreases by at least $(1-\alpha)\,\delta_v(F)$. Start with $F=s_{x,i}$, for
which the first sum is at most $2G_x$, and in each step choose the site $v\ne y$ with the largest $\delta_v(F)$. Then
$\delta_w(F)\to0$ for all $w\ne y$, while $\delta_y(F)\le2G_x$. The covariance $\lan F;s_{y,j}\ran$ does not change in
these steps, because $s_{y,j}$ does not depend on $s_v$. The covariance of two real functions is at most a quarter of the
product of their oscillations, and the oscillation of $F$ is at most $\sum_w\delta_w(F)$. In the limit we obtain
\[
 |u(\mathsf h)|=|\lan s_{x,i};s_{y,j}\ran|\le\tfrac14\cdot2G_x\cdot2=G_x\le2^{-d(x,y)} .
\]

\emph{Step 3: interpolation.} Let $\mathcal G$ be a bounded, simply connected domain with smooth boundary such that
$\overline{\mathcal G}\subset\{\Re z>0\}$ and $\mathcal G$ contains $\mathcal Q$ and the interval
$\mathcal I=[\mathsf h_0,\mathsf h_0+1]$. Let $C_1\ge1$ be the constant of Step~1 for $\overline{\mathcal G}$. Let
$\omega$ be the continuous function on $\overline{\mathcal G}$ that is $1$ on $\mathcal I$, $0$ on $\partial\mathcal G$
and harmonic in $\mathcal G\setminus\mathcal I$. The function $\log(|u|/C_1)$ is subharmonic and at most $0$ on
$\mathcal G$. By Step~2 it is at most $-(\log2)\,d(x,y)$ on $\mathcal I$. By the maximum principle
$\log(|u|/C_1)\le-(\log2)\,d(x,y)\,\omega$ on $\mathcal G$. Since $\omega$ has a positive minimum on $\mathcal Q$, this
proves (c) for $x\ne y$. For $x=y$ it is Step~1. \qed

\subsection{Proof of Theorem~\ref{thm:phi4}}\label{ss:phi4}

We follow the block-spin approximation of Simon and Griffiths \cite{SG}. For rotors it is due to
Dunlop and Newman \cite{DN}. Let
\begin{equation}\label{eq:phiD}
 \Phi(t)=\int e^{ts_1}d\sigma(s)=\sum_{k\ge0}\frac{t^{2k}}{4^kk!\,(D/2)_k},\qquad
 (a)_k=a(a+1)\cdots(a+k-1).
\end{equation}
Then $\log\Phi(t)=\frac{t^2}{2D}-\frac{t^4}{4D^2(D+2)}+O(t^6)$ as $t\to0$. Since $(D/2)_k>(D/2)^k$ for
$k\ge2$, we have $\Phi(t)<e^{t^2/2D}$ for $t>0$. Also $\log\Phi(t)\le t$ for $t\ge0$. So the continuous
function $\bigl(\frac{t^2}{2D}-\log\Phi(t)\bigr)\frac{1+t^2}{t^4}$ is positive on $(0,\infty)$ and stays
away from $0$ at both ends. Hence there is $c_1=c_1(D)>0$ with
\begin{equation}\label{eq:logbound}
 \log\Phi(t)\le\frac{t^2}{2D}-c_1\frac{t^4}{1+t^2}\qquad(t\ge0).
\end{equation}

Let $\beta_x\in\R$ and $J_{xy}\ge0$. For $n\ge1$ take $n$ rotors $s_{x,1},\dots,s_{x,n}$ at each $x\in V$ (the
second index now numbers the rotors) and let $S_x=n^{-3/4}\sum_is_{x,i}$. Consider
\[
 Z_n(h)=\int\exp\Bigl(\tfrac D2\sum_x(\sqrt n-\beta_x)|S_x|^2+\sum_{\{x,y\}}J_{xy}S_x\cdot S_y+\sum_xh_x\cdot S_x\Bigr)
 \prod_{x,i}d\sigma(s_{x,i}).
\]
Up to a positive constant factor this is the partition function of a rotor model on $V\times\{1,\dots,n\}$.
Its couplings are $\frac Dn(1-\beta_xn^{-1/2})$ inside the block at $x$ and $n^{-3/2}J_{xy}$ between blocks,
and its fields are $n^{-3/4}h_x$. For large $n$ the couplings are non-negative. By Theorem~\ref{thm:main},
$Z_n(h)\ne0$ for $h\in\Omega^V$.

The exponent in $Z_n$ is $\frac12\lan S,\mathcal AS\ran+\lan h,S\ran$, where
$\mathcal A=D\sqrt n-D\beta+J$ is a real symmetric matrix on $\R^V$, acting on each component, with
$\beta=\diag(\beta_x)$. For large $n$ it is positive definite. The Gaussian identity
\[
 e^{\frac12\lan S,\mathcal AS\ran+\lan h,S\ran}=\det(2\pi\mathcal A)^{-D/2}\int_{(\R^D)^V}
 e^{-\frac12\lan\chi-h,\mathcal A^{-1}(\chi-h)\ran+\lan\chi,S\ran}\,d\chi
\]
holds for real $h$ and, since both sides are entire in $h$, for all $h\in(\C^D)^V$. Integrate over the
rotors and substitute $\chi=\sqrt n\,\eta$. This gives $Z_n(h)=c_n\,\widetilde Z_n(h)$ with $c_n>0$ and
\[
 \widetilde Z_n(h)=\int\exp\Bigl(-\tfrac n2\lan\eta,\mathcal A^{-1}\eta\ran+\sqrt n\,\lan h,\mathcal A^{-1}\eta\ran
 -\tfrac12\lan h,\mathcal A^{-1}h\ran+n\sum_x\log\Phi(n^{-1/4}|\eta_x|)\Bigr)d\eta .
\]
As $n\to\infty$, $\mathcal A^{-1}\to0$, $\sqrt n\,\mathcal A^{-1}\to\frac1D$ and
$n\mathcal A^{-1}-\frac{\sqrt n}D\to\frac{D\beta-J}{D^2}$, while
$n\log\Phi(n^{-1/4}|\eta_x|)=\frac{\sqrt n}{2D}|\eta_x|^2-\frac{|\eta_x|^4}{4D^2(D+2)}+O(n^{-1/2})$. So, with
$\eta=D\varphi$, the exponent converges to
\begin{equation}\label{eq:limitS}
 -\sum_x\Bigl(\frac{D^2}{4(D+2)}|\varphi_x|^4+\frac{D\beta_x}2|\varphi_x|^2\Bigr)
 +\sum_{\{x,y\}}J_{xy}\,\varphi_x\cdot\varphi_y+\sum_xh_x\cdot\varphi_x .
\end{equation}
For the domination, \eqref{eq:logbound} bounds the real part of the exponent by
\[
 C(1+|\eta|^2)-c_1\sum_x\frac{|\eta_x|^4}{1+|\eta_x|^2/\sqrt n},
\]
with $C$ uniform for large $n$ and $h$ in a compact set. If $\sqrt n\ge2K$, then
$\frac{|\eta_x|^4}{1+|\eta_x|^2/\sqrt n}\ge K|\eta_x|^2-K^2$: for $|\eta_x|^2\le\sqrt n$ the left side is at least
$\frac12|\eta_x|^4\ge K|\eta_x|^2-\frac12K^2$, and for $|\eta_x|^2>\sqrt n$ it is at least
$\frac12\sqrt n|\eta_x|^2\ge K|\eta_x|^2$. With $K$ large, the integrand is dominated by a constant times
$e^{-|\eta|^2}$. So $\widetilde Z_n(h)$ converges, locally uniformly in $h$, to a positive constant times the
integral of the exponential of \eqref{eq:limitS}. This limit is positive for real $h$. By Hurwitz's theorem
it has no zeros in $\Omega^V$.

This is Theorem~\ref{thm:phi4} for $\lambda_x=\frac{D^2}{4(D+2)}$ and arbitrary $b_x=\frac12D\beta_x\in\R$ and
$J_{xy}\ge0$. The substitution $\varphi_x=\kappa_x\varphi_x'$ with $\kappa_x>0$ multiplies $\lambda_x$ by $\kappa_x^4$ and
maps the assumptions on $b$, $J$ and $h$ into themselves. So all $\lambda_x>0$ are covered. \qed

\section{Remarks}\label{sec:remarks}

\begin{remark}[Two and three components]\label{rem:D3}
Let $D=3$ and $u=q_1+iq_2$, $v=q_1-iq_2$. Then $L(q)=\max(|u|,|v|)$, so $\B$ is a bidisc, and $\Pn$ consists
of all polynomials $p=\sum_{a,b\le N}p_{ab}u^av^b$. On the real sphere $v=\bar u$, and one computes
\begin{equation}\label{eq:D3}
 \int_{S^2}P\,d\sigma=\frac1{N+1}\sum_{a=0}^N\binom Na^{-1}p_{aa}.
\end{equation}
So for $D=3$ Theorem~\ref{thm:grace} is Grace's theorem in the form of a contraction: if $p$ has no zeros
for $|u|,|v|\le1$, then the sum in \eqref{eq:D3} is not zero. For $N=1$ this is Asano's contraction. For
$D=2$ the Lie ball is a disc, $\Pn$ is the space of polynomials in $q$ of degree at most $2N$, and
Theorem~\ref{thm:grace} is again a case of the classical theorem: the mean is $4^{-N}\binom{2N}{N}$ times the apolar pairing of $p$ with $(1+q^2)^N$, whose zeros
$\pm i$ lie in the closed disc.
\end{remark}

\begin{remark}[The sphere matters]\label{rem:sphere}
Lieb and Sokal \cite{LS} couple general single-spin transforms by the operator
$\exp(J\sum_i\partial_{h_i}\partial_{h'_i})$. For $D\ge3$ isotropic couplings do not preserve the class of
all rotation-invariant transforms without zeros in $\Omega$, so a proof for $D\ge3$ has to use more than the
single-site Lee--Yang property. For example, $f(h)=1+h\cdot h$ has no zeros in $\Omega$ by
Lemma~\ref{lem:tube}(c). But for $J>0$
\begin{equation}\label{eq:example}
 \exp\Bigl(J\sum_{i=1}^D\partial_{h_i}\partial_{h_i'}\Bigr)f(h)f(h')\Big|_{h=h'=ze_1}
 =z^4+(2+4J)z^2+1+2DJ^2 .
\end{equation}
As a polynomial in $z^2$ the right side has discriminant $8J\,(2-(D-2)J)$. This is negative for
$J>\frac2{D-2}$, and then no zero is imaginary. (The transform $f$ comes from the distribution
$(1+\Delta)\delta_0$ and not from a positive measure.)
\end{remark}

\begin{remark}[The sign matters]\label{rem:anti}
The assumption $\eps\ge0$ is needed in Corollary~\ref{cor:finite}: for three rotors with $D=4$ the integral of
$\prod_{x<y}(1-\frac12s_x\cdot s_y)^2\prod_x(1+zs_{x,1})$ equals $\frac{3493}{3072}-\frac{163}{1024}z^2$, which has two real zeros. 

The assumption $J\ge0$ is needed in Theorem~\ref{thm:main} for every $D\ge2$. Take two rotors with coupling $J<0$ and the field $ze_1$
at both sites. If $|J|$ is large, then not all zeros of $Z$ are imaginary. Otherwise the proof of Corollary~\ref{cor:thermo}(b) would
apply to $S=s_{1,1}+s_{2,1}$ and give $\lan S^4\ran\le3\lan S^2\ran^2$ in zero field. Let $a=1+s_1\cdot s_2$. Then $|s_1+s_2|^2=2a$, and by rotation invariance
the direction of $s_1+s_2$ is uniform and independent of $a$. Since $\int u_1^2\,d\sigma(u)=\frac1D$ and $\int u_1^4\,d\sigma(u)=\frac3{D(D+2)}$, we get
\[
 \lan S^2\ran=\frac{2\lan a\ran}D,\qquad \lan S^4\ran=\frac{12\lan a^2\ran}{D(D+2)},
\]
so the inequality says $\lan a^2\ran/\lan a\ran^2\le\frac{D+2}D$. The density of $a$ on $(0,2)$ is proportional to
$e^{-|J|a}\bigl(a(2-a)\bigr)^{(D-3)/2}$. As $J\to-\infty$, the first two moments of $|J|a$ converge to those of the gamma distribution with shape parameter
$\frac{D-1}2$. Hence $\lan a^2\ran/\lan a\ran^2\to\frac{D+1}{D-1}>\frac{D+2}D$, a contradiction.
\end{remark}

\begin{remark}[The lemma on chains]\label{rem:chain}
The assertion of Lemma~3.1 of \cite{Koz26} that we quoted in Section~\ref{ss:status} fails already for a chain of two rotors, for all $D\ge2$ and $J>0$. Let $\Psi$ be its generating function and $\psi(w)=\Psi(1,1,w)$. We claim that
the entire function $\psi$ has a zero $w$. The assertion excludes this, since $\zeta_1=\zeta_2=1$.

Given $w\in\C$, choose $a,b\in\C$ with $a^2=\frac{1+w}2$ and $b^2=\frac{1-w}2$. The vectors $z_1=(a,b,0,\dots,0)$ and $z_2=(a,-b,0,\dots,0)$ satisfy $z_1\cdot z_1=z_2\cdot z_2=1$,
$z_1\cdot z_2=w$ and $|z_1|^2=|z_2|^2\le1+|w|$. So $|\psi(w)|\le e^{J+2(1+|w|)^{1/2}}$, and $\psi$ has order at most $\frac12$. It is not constant: with $z_1=e_1$ and $z_2=\pm e_1$ we get
\[
 \psi(1)-\psi(-1)=2\int\!\!\int e^{J s\cdot s'}\sinh(s_1)\sinh(s'_1)\,d\sigma(s)\,d\sigma(s')
 \ge2J\,\Bigl|\int s\,\sinh(s_1)\,d\sigma(s)\Bigr|^2>0 .
\]
For the first inequality expand $e^{Js\cdot s'}$ in powers of $J$. All terms are non-negative, because $(s\cdot s')^k$ is a positive semidefinite kernel, and the term with $k=1$ is the
right side. By Hadamard's theorem an entire function of order less than $1$ without zeros is constant. So $\psi$ has a zero.
\end{remark}

\needspace{8\baselineskip}
\section{Formal verification}\label{sec:verify}

All theorems, corollaries and lemmas of this paper are proved in Lean~4 with Mathlib. The code is at
\[
\text{\small\url{\codeurl}}
\]
The file \texttt{lean/LeeYang/Challenge.lean} contains the definitions and the statements of all theorems, corollaries and
lemmas, and of the claims of Section~\ref{sec:remarks} that Table~\ref{tab:lean} lists. It imports only Mathlib and contains no
proofs, so a reader who wants to know what has been verified needs to read only this file. The proofs are in
\texttt{lean/LeeYang/Solution.lean} and the files that it imports. The file \texttt{lean/LeeYang/Check.lean} checks them against
the statements, prints the axioms, and gives examples that satisfy the hypotheses of Theorems~\ref{thm:main}, \ref{thm:heat}
and~\ref{thm:grace}. To replay the verification, run in the folder \texttt{lean}
\begin{center}
\texttt{lake exe cache get}\qquad\texttt{lake build}
\end{center}
The versions of Lean and Mathlib are fixed by the files \texttt{lean-toolchain} and \texttt{lake-manifest.json}. The only
axioms are the standard ones of Mathlib: \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The code contains no
\texttt{sorry} and no \texttt{native\_decide}.

\begin{table}[!htbp]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
Paper & Lean statement & Lean proof\\
\midrule
Theorem \ref{thm:main} & \mbox{\texttt{Challenge.Thm\_1\_1\_a}}, \mbox{\texttt{Challenge.Thm\_1\_1\_b}} & \mbox{\texttt{MainThm.main\_ne\_zero}}, \mbox{\texttt{MainThm.main\_zeros}}\\
Theorem \ref{thm:aniso} & \mbox{\texttt{Challenge.Thm\_1\_2\_a}}, \mbox{\texttt{Challenge.Thm\_1\_2\_b}}, \mbox{\texttt{Challenge.Thm\_1\_2\_c}} & \mbox{\texttt{MainThm.aniso\_ne\_zero}}, \mbox{\texttt{MainThm.aniso\_zeros}}, \mbox{\texttt{Solution.thm\_1\_2\_c}}\\
Theorem \ref{thm:phi4} & \mbox{\texttt{Challenge.Thm\_1\_3}} & \mbox{\texttt{Phi4.phi4\_ne\_zero}}\\
Corollary \ref{cor:thermo}(a) & \mbox{\texttt{Challenge.Cor\_1\_4\_a}} & \mbox{\texttt{Cor14.mag\_div\_antitone}}, \mbox{\texttt{Cor14.chi\_par\_le}}, \mbox{\texttt{Cor14.chi\_perp\_eq}}\\
Corollary \ref{cor:thermo}(b) & \mbox{\texttt{Challenge.Cor\_1\_4\_b}} & \mbox{\texttt{Cor14.cumulant\_sign}}, \mbox{\texttt{Cor14.moment\_bound}}\\
Corollary \ref{cor:thermo}(c) & \mbox{\texttt{Challenge.Cor\_1\_4\_c}} & \mbox{\texttt{Pressure.pressure}}\\
Corollary \ref{cor:corr}(a) & \mbox{\texttt{Challenge.Cor\_1\_5\_a}} & \mbox{\texttt{Cor15a.mag\_closure}}, \mbox{\texttt{Cor15a.mvec\_grad}}\\
Corollary \ref{cor:corr}(b) & \mbox{\texttt{Challenge.Cor\_1\_5\_b}} & \mbox{\texttt{Cor15b.trunc\_le}}\\
Corollary \ref{cor:corr}(c) & \mbox{\texttt{Challenge.Cor\_1\_5\_c}}, \mbox{\texttt{Challenge.Cor\_1\_5\_c\_dist}} & \mbox{\texttt{Cor15c.mass\_gap}}, \mbox{\texttt{Solution.cor\_1\_5\_c\_dist}}\\
Theorem \ref{thm:heat} & \mbox{\texttt{Challenge.Thm\_3\_1}} & \mbox{\texttt{HeatThm.heat\_flow}}\\
Theorem \ref{thm:grace} & \mbox{\texttt{Challenge.Thm\_4\_1}} & \mbox{\texttt{GraceThm.grace}}\\
Theorem \ref{thm:poly} & \mbox{\texttt{Challenge.Thm\_5\_1}} & \mbox{\texttt{PolyThm.poly\_ne\_zero}}\\
Corollary \ref{cor:finite} & \mbox{\texttt{Challenge.Cor\_5\_2}} & \mbox{\texttt{MainThm.finite\_zeros}}\\
\midrule
Lemma \ref{lem:tube} & \mbox{\texttt{Challenge.Lem\_2\_1}} & \mbox{\texttt{LemTube.lem\_2\_1}}\\
Lemma \ref{lem:factors} & \mbox{\texttt{Challenge.Lem\_2\_2}} & \mbox{\texttt{LemTube.lem\_2\_2}}\\
Lemma \ref{lem:lie} & \mbox{\texttt{Challenge.Lem\_2\_3}} & \mbox{\texttt{LemTube.lem\_2\_3}}\\
Lemma \ref{lem:PN} & \mbox{\texttt{Challenge.Lem\_2\_4}} & \mbox{\texttt{PNSpace.lem\_2\_4}}\\
Lemma \ref{lem:lap} & \mbox{\texttt{Challenge.Lem\_2\_5}} & \mbox{\texttt{LemLap.lem\_2\_5}}\\
The generator $\Theta$ & \mbox{\texttt{Challenge.Generator}} & \mbox{\texttt{PNSpace.generator}}\\
Lemma \ref{lem:generic} & \mbox{\texttt{Challenge.Lem\_3\_2}} & \mbox{\texttt{LemFlow.lem\_3\_2}}\\
Lemma \ref{lem:first} & \mbox{\texttt{Challenge.Lem\_3\_3}} & \mbox{\texttt{LemFlow.lem\_3\_3}}\\
Lemma \ref{lem:chart} & \mbox{\texttt{Challenge.Lem\_3\_4}} & \mbox{\texttt{Lorentz.lem\_3\_4}}\\
Lemma \ref{lem:flat} & \mbox{\texttt{Challenge.Lem\_3\_5}} & \mbox{\texttt{Lorentz.lem\_3\_5}}\\
\midrule
Remark \ref{rem:D3}, $D=3$ & \mbox{\texttt{Challenge.Rem\_7\_1\_three}} & \mbox{\texttt{Rem71.rem\_7\_1\_three}}\\
Remark \ref{rem:D3}, $D=2$ & \mbox{\texttt{Challenge.Rem\_7\_1\_two}} & \mbox{\texttt{Rem71.rem\_7\_1\_two}}\\
Remark \ref{rem:sphere} & \mbox{\texttt{Challenge.Rem\_7\_2}} & \mbox{\texttt{Rem72.rem\_7\_2}}\\
Remark \ref{rem:anti}, $D=4$ & \mbox{\texttt{Challenge.Rem\_7\_3}} & \mbox{\texttt{Rem73.rem\_7\_3}}\\
\bottomrule
\end{tabular}
\caption{Paper statements and Lean declarations, written as \texttt{Module.declaration}. The module
\texttt{Name} is the file \texttt{lean/LeeYang/Name.lean}. Namespaces are omitted: they are \texttt{Challenge} and \texttt{Solution} in the files with these names, and \texttt{LeeYang} in all others.}
\label{tab:lean}
\end{table}

\paragraph{Conventions in the code.} The number of components is $D=m+2$ with a natural number $m$, so all $D\ge2$ are covered. The
components are numbered from $0$. A sum over pairs $\{x,y\}$ is one half of the sum over the ordered pairs $x\ne y$. A polynomial $p\in\Pn$ is given
by a homogeneous polynomial $\Ph(X_0,X)$, and $e^{t\Delta}p$ by the exponential series of \eqref{eq:lap}. In
Corollary~\ref{cor:corr}(c) the bound is stated for every integer $n\le d(x,y)$, which includes $d(x,y)=\infty$, and
\texttt{Cor\_1\_5\_c\_dist} states it with $d(x,y)$ itself. In the lemmas $\Pn$ is a space of functions on $\C^d$, as in
Section~\ref{sec:prelim}, and $\Delta$ and $\Theta$ are characterized by \eqref{eq:lap} and by $(e^{\tau\Theta}p)(q)=p(e^{-\tau}q)$. In
Lemma~\ref{lem:generic} the measure is Lebesgue measure in the coordinates of any basis of $\Pn$. In Lemma~\ref{lem:flat} the polynomial $g$ is the
restriction of a polynomial on $\C^D$, and the conclusion is proved for every admissible $e_0$ and every orthonormal basis that contains it.

\paragraph{Where the two proofs differ.} The Lean proofs of Theorems~\ref{thm:main}, \ref{thm:aniso}, \ref{thm:heat},
\ref{thm:grace} and~\ref{thm:poly} follow Sections~\ref{sec:prelim}--\ref{sec:proofs}. Elsewhere some steps
take another route. In Corollary~\ref{cor:thermo}(a) and~(b) limits of even polynomials with imaginary zeros replace the product
\eqref{eq:prod} from Hadamard's theorem, and the transverse susceptibility is computed from an infinitesimal rotation of the spins. In Corollary~\ref{cor:thermo}(c) and in Step~3 of Corollary~\ref{cor:corr}(c) the
theorems of Vitali and of harmonic measure are replaced by the three-lines theorem. In Step~2 of
Corollary~\ref{cor:corr}(c) the contraction bound uses cruder constants that depend on $D$. In Theorem~\ref{thm:phi4} each block has $n=k^4$
rotors, and one Gaussian integral is used for each site and each pair. The formal verification covers the
statements in Table~\ref{tab:lean}. It does not cover the other sentences of this text. In particular, the statement on
$J<0$ in Remark~\ref{rem:anti}, Remark~\ref{rem:chain}, the comparisons with the literature and the historical claims are not formalized.

\FloatBarrier
\paragraph{Acknowledgments.} This work was produced with material assistance from Beyond, a research system operated by Nth
Research Collective, which assisted with the development of the proofs, the formal verification and the text. The author accepts full
responsibility for all mathematical claims, proofs and verification artifacts.

\end{document}